\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,margin=1.02in,top=.92in,bottom=.98in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Doubly-Efficient Multi-Server PIR with 2 to the O((log log n) squared) Communication},pdfauthor={Guy Zyskind}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\F}{\mathbb F_2}
\newcommand{\eps}{\varepsilon}
\newcommand{\ev}{\operatorname{ev}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\pa}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\ind}{1}

\newcommand{\Ltr}{\mathcal L}

\numberwithin{equation}{section}
\title{\bfseries\fontsize{17}{20}\selectfont Doubly-Efficient Multi-Server PIR\\[2pt]with $2^{O((\log\log n)^2)}$ Communication}
\author{Guy Zyskind\\[-1pt]\normalsize University of Miami\\[-1pt]
\normalsize\href{mailto:guyzyskind@miami.edu}{\texttt{guyzyskind@miami.edu}}}
\date{}
\IfFileExists{lmmi5.pfb}{}{\DeclareMathSizes{10}{10}{7}{6}\DeclareMathSizes{10.95}{10.95}{8}{6}\DeclareMathSizes{9}{9}{7}{6}}
\DeclareMathSizes{17}{14}{10.95}{9}
\begin{document}
\pagenumbering{roman}
\maketitle
\thispagestyle{plain}
\vspace{0.25em}
\begingroup
\renewenvironment{abstract}{\begin{center}\bfseries Abstract\end{center}
  \begin{list}{}{\setlength{\leftmargin}{1.1em}\setlength{\rightmargin}{1.1em}
                 \setlength{\listparindent}{1.3em}\setlength{\parsep}{0pt}}
  \item\relax}{\end{list}}
\begin{abstract}
We improve Ragavan's communication bound for doubly-efficient two-server PIR
from $2^{O((\log\log n)^3)}$ to $2^{O((\log\log n)^2)}$,
matching his bound for ordinary two-server PIR.

For doubly-efficient $p$-server PIR, we reduce the power of $\log\log n$
from $2\ceil{\log p}+1$ to two.
For every fixed $p\ge2$ and $\eps>0$, our one-round protocol has perfect
correctness, perfect privacy against any $p-1$ servers,
$2^{O_{p,\eps}((\log\log n)^2)}$ communication and client time, and
$O_{p,\eps}(n^\eps)$ online time per server after polynomial preprocessing.
The servers read bits nonadaptively from a linear encoding of the database
and combine them by fixed XOR circuits.

For two servers we also bound the storage and preprocessing time by
$n^{2^{O(\log^2(2/\eps))}}$, improving the cubic power in
Ragavan's storage exponent to two. The same queries and answer
functions work for every $\eps$. The leading constant in our upper bound
on the logarithm of communication is the same as in his ordinary
two-server protocol, less than $3.777$.

For the multi-server result we separate a product of two servers' bits
by assigning consecutive intervals to its factors. Increasing the
accuracy on one interval moves the start of the next. A telescoping
identity shows that all terms of low error order still cancel.
We use the identity twice. First we keep the dependence on the
record local and set aside a short product for each server. Then
we fix the record bits in these products and finish the separations
with a sum of products whose size is small enough for fast evaluation.
\end{abstract}
\endgroup
\clearpage
\section*{Statement on AI Use}\label{sec:ai}
\pdfbookmark[1]{Statement on AI Use}{ai-use}
The author worked with OpenAI's ChatGPT and Codex to extend his
earlier multi-server PIR results. ChatGPT suggested pursuing a
quadratic communication exponent for fast retrieval. The author
set the goal of reaching it for every fixed number of servers
when all but one collude. He also asked how the storage cost
compares with the earlier two-server construction.

ChatGPT and Codex developed the constructions and proofs, including
the identity on consecutive intervals and the two-server storage
analysis, and drafted the manuscript. Anthropic's Claude Fable~5.2
independently reviewed the original proofs and contributed to
their Lean formalization. Codex added checks for the two-server
argument. Appendix~\ref{sec:verification} describes their scope.

\clearpage
\pagenumbering{arabic}
\section{Introduction}

Does fast online retrieval cost extra communication when all but
one server may collude? In private information retrieval
(PIR)~\cite{CGKS}, a client reads one bit of a database while
hiding its index. If the servers store only copies of the $n$-bit
database, they must read at least $n$ bits between them in expectation.
Beimel, Ishai and Malkin~\cite{BIM} proved this bound and showed how
to reduce the work per query by preprocessing the database.

Henzinger and Ragavan~\cite[Section~7, Question~2]{HR} asked whether
a constant number of servers could achieve information-theoretic
privacy with polynomial storage, $n^{1-\Omega(1)}$ online time and
$n^{o(1)}$ communication. Ragavan~\cite{R} achieved all three.
His communication bound for fast retrieval is larger than the
one for ordinary PIR even with two servers.

Write $J=\ceil{\log(2+\log n)}$, with logarithms to base two.
For two servers, Ragavan obtained $2^{O(J^2)}$ communication in
ordinary PIR and $2^{O(J^3)}$ with polynomial preprocessing and
$O_\eps(n^\eps)$ online time~\cite[Theorems~5.1 and~9.1]{R}.
For $p$ servers with privacy against any $p-1$, his doubly-efficient
protocol communicates $2^{O_{p,\eps}(J^{2r+1})}$ bits, where
$r=\ceil{\log p}$~\cite[Theorem~9.16]{R}. The direct separation of
products in~\cite{Z} gives the quadratic exponent for this privacy
threshold with a scan of the database. We obtain the same exponent
for fast online retrieval.

\begin{theorem}\label{thm:main}
Fix $p\ge2$ and $0<\eps\le1$. There is a one-round PIR protocol
for an $n$-bit database with the following properties.
\begin{itemize}
\item Retrieval is exact for every choice of coins. The joint queries
of any $p-1$ servers have the same distribution for every target.
\item Total communication in bits and client time are
$2^{O_{p,\eps}(J^2)}$.
\item Deterministic preprocessing time and storage are
$n^{O_{p,\eps}(1)}$. The stored string is linear over $\F$ in the
database.
\item Each server takes $O_{p,\eps}(n^\eps)$ online time, including
address generation. It makes nonadaptive bit probes and uses a fixed
XOR circuit of the same size bound on the probed bits.
\end{itemize}
\end{theorem}

For three servers with privacy against two, for instance, the
power of $J$ in the fast protocol drops from five to two.
The model is a word RAM with words of $O_{p,\eps}(\log n)$ bits
long enough to address the stored string. The construction is uniform.
The storage exponent depends very strongly on $p$ and $1/\eps$.

\pa{Two servers}
For $L=\log(2/\eps)$, Ragavan's fast two-server protocol uses
$n^{2^{O(L^3)}}$ storage and preprocessing time~\cite[Theorem~9.1]{R}.
A separate construction lets us reduce the cubic power to two
while retaining the leading constant in his communication bound
for ordinary PIR. Write $c_*$ for the constant defined at the
start of Section~\ref{sec:quant}.

\begin{theorem}\label{thm:quant}
There is a two-server protocol with the correctness, privacy and
online guarantees of Theorem~\ref{thm:main} for which the queries,
answer functions and decoding are independent of $\eps$.
Total communication in bits and client time are at most
\[
       2^{c_* J^2+O(J\log(J+1))}, \qquad c_*<3.777 .
\]
For each $0<\eps\le1$ both servers can use the same linear encoding.
Storage per server and deterministic preprocessing time are
$O_\eps(n^{C(\eps)})$, where
\[
       \log C(\eps)\le c_* L^2+O(L\log(L+1)).
\]
\end{theorem}

The constants inside the exponents are absolute. The bound on
online time is for fixed $\eps$ as $n$ grows. The bound on $C$
describes how the polynomial exponent grows as $\eps$ tends to zero.
Allowing more online work lets us descend further into the recursion
before tabulation. At the stopping height we store a bit for every
tuple of inputs to the remaining polynomials. The same count of
query indices then controls communication at the top of the recursion
and storage at the stopping height.

\pa{Why the order matters}
Consider a product of $d$ bits held by one server and $s$ bits held by
another. The client can give them correlated masks for each pair of
bits. We want one polynomial computable by the second server whose
highest-degree terms in its $s$ bits agree with the product. The
remaining terms use fewer of those bits, so we can repeat the procedure.

For just one old bit a majority polynomial gives any prescribed
accuracy $h$ using $2h-1$ incoming positions. Allocating that many
positions to each of $d$ bits would cost $d(2h-1)$. Instead we sum
products of successive differences. The total length is only
$d+2h-2$. Each summand uses one masked bit or one plain bit at each
position. In particular, a mask in this sum refers to just one old
factor. This last property controls the cost of tabulating a server's
answer.

As the incoming product shrinks, even $d$ positions can be too many.
We then use the same identity on unequal groups, with a compressed
form of Ragavan's row polynomial on the smallest subproblems. The
result uses $O(h+\log(2d))$ positions. The logarithm of the number
of separated summands is $O(h+d^{3/4}h^{1/4})$. The power of $h$
in the second term makes the sum over all passes converge geometrically.

\pa{Why we postpone the last few factors}
We run a short PIR protocol on each block of the address, as
in~\cite{Z}. In the first passes each factor depends on a bounded
number of blocks. We stop each insertion while it still has a small
incoming product. Once all servers have entered, the blocks in all
such products together occupy only a small fraction of the address.
We enumerate their values. In the remaining passes a factor can then
split into many descendants without adding a single unknown record
bit to their joint input. The server sums over the descendants of each
original factor to form a small truth table. The
concatenation of these tables specifies a probe.

\pa{Storage and online work}
With a growing number of noncolluding servers, Lazzaretti
et al.~\cite{LLF} and Ghoshal et al.~\cite{GLM} obtain
$n^{o(1)}$ online work with $n^{1+o(1)}$ storage per server.
For two servers, Henzinger and Ragavan~\cite{HR} achieve
$O(n^{0.82})$ bit probes per server with $O(n\sqrt{\log n})$
bits of storage. They subsequently reduced the storage to $n+1$
bits per server at the same probe bound~\cite{HRM}. The two
servers store different encodings. Here we allow polynomial storage
so that we can choose the online exponent arbitrarily small while
keeping communication quasi-polylogarithmic.

\pa{Communication without preprocessing}
Dvir and Gopi~\cite{DG} achieved $2^{O(\sqrt{\log n\log\log n})}$
communication for two servers. Alman, Huang and Yeo~\cite{AHY}
obtained the same bound for any fixed $p$ with privacy against
$p-1$ servers. For two servers, Ball, Podolskii and
Prior~\cite[Theorem~22]{BPP} obtained the $2^{O(J^2)}$ bound
in concurrent work. Wang~\cite{WA} achieved this bound in
field elements for arithmetic PIR over every finite field.

\pa{Relation to earlier constructions}
Ragavan's binary server tree builds on Barkol, Ishai and
Weinreb~\cite{BIW}. Our protocol instead uses the pairwise masks of
Ball, Podolskii and Prior~\cite{BPP}, the binary row method
of Ragavan~\cite{R} and its use with masked products as in
Bhattacharyya~\cite{Bha} and Zyskind~\cite{Z}.
The expansion by successive differences is related to the flat
extension in~\cite[Lemma~7]{BPP}. Here the positions are distinct,
and varying the length assigned to one factor shifts the arguments
of every later factor. We adapt the backward evaluation of ordered
lists from~\cite[Appendix~A.3]{BPP} and the field reduction
of~\cite[Lemma~9.10]{R}. Appendices~\ref{sec:counts}
and~\ref{sec:row} give the counting and interpolation argument
needed for the row polynomial.

\section{Products on ordered intervals}\label{sec:ordered}

Let $g_1,\ldots,g_d$ be old bits and $u_1,\ldots,u_s$ incoming bits.
Write $G=\prod_i g_i$, $U_I=\prod_{j\in I}u_j$ and $U=U_{[s]}$.
One server holds $g$ and the other holds $u$. Call them the old
and incoming servers, respectively. The old server gets $b_{ji}$
and the incoming server gets
\begin{equation}\label{eq:mask}
                   v_{ji}=b_{ji}+u_j g_i.
\end{equation}
In the identities of this section all bits are arbitrary.
We call a polynomial $F(u,v)$ accurate to order $h$ if after the
substitution~\eqref{eq:mask} its multilinear expansion in $u$ is
\begin{equation}\label{eq:accuracy}
         F(u,b+u g^\top)=GU+
             \sum_{R\subseteq[s],\ |R|\ge h}
                         C_R(g,b) U_{[s]\setminus R}.
\end{equation}
Here $[s]=\{1,\ldots,s\}$ and $R$ is the set of omissions. A polynomial has order at least
$e$ if all its terms omit at least $e$ positions. On disjoint
intervals orders add under multiplication. Right padding multiplies
by the product of the new $u$'s and leaves the omission set unchanged.

\begin{lemma}[Ordered composition]\label{lem:ordered}
Fix $h\ge1$. Partition the old slots into $t$ ordered groups with products $G_i$.
For $1\le k\le h$, let $F_{i,k}$ have accuracy $k$ on any $m_i(k)$ consecutive
positions, using only their incoming bits and masks for group $i$.
Set $F_{i,0}=0$ and $m_i(0)=0$. For $0\le e<h$ put
\[
 l_i(e)=\max\{m_i(e),m_i(e+1)\},\qquad
 D_{i,e}=F_{i,e+1}+F_{i,e},
\]
padding both terms to $l_i(e)$ on the right. On any interval of length
\[
           s\ \ge\ \max_{\sum_i e_i<h}\sum_{i=1}^t l_i(e_i)
\]
the following sum has accuracy $h$.
\begin{equation}\label{eq:compose}
      \sum_{e_1+\cdots+e_t<h}
             D_{1,e_1}D_{2,e_2}\cdots D_{t,e_t}\,
             U_{\rm tail}.
\end{equation}
The indices $e_i$ are nonnegative integers. Read each product from
left to right, giving each factor the next $l_i(e_i)$ positions
and using the remaining positions for the tail.
\end{lemma}
\begin{proof}
Induct on the number of groups. With no groups the expression is
just the padding product. Fix $e_1=e$. The suffix has accuracy
$h-e$ on its own interval by induction, since every allowed choice
of its indices fits there. The first difference has order at least
$e$. For $e>0$ this follows by cancellation of the two leading
products, and for $e=0$ it is automatic. Thus errors in the suffix
contribute only at order at least $h$.

Replace each suffix by its leading product. Its old factor
$\prod_{i>1}G_i$ is independent of $e$, and its incoming product
pads the first difference to the full length $s$. Now all copies
of $F_{1,k}$ start at the same position and end with the same
padding. The sum over $e=0,\ldots,h-1$ telescopes to $F_{1,h}$
padded to $s$. This proves~\eqref{eq:accuracy}.
\end{proof}

\begin{lemma}[One mask per position]\label{lem:short}
For $s\ge d+2h-2$ there is a polynomial of accuracy $h$
which is a sum of $2^{O(s)}$ products. Each product uses exactly
one of $u_j,v_{j1},\ldots,v_{jd}$ at each position $j$.
The products can be listed in $2^{O(s)}$ time.
\end{lemma}
\begin{proof}
For one old bit $g_i$ let $M$ be the multilinear majority
polynomial on $m=2k-1$ bits. For each monomial $X^A$ of $M$
take $\prod_{j\in A}v_{ji}\prod_{j\notin A}u_j$. After substitution,
the coefficient of $U_{[m]\setminus R}$ is $b_{R,i}$ times the
coefficient of $Z^R$ in $M(g_i\mathbf 1+Z)$, where
$b_{R,i}=\prod_{j\in R}b_{ji}$. The latter polynomial equals
$g_i$ on all inputs of weight below $k$. Boolean inversion gives the
claimed accuracy. Apply Lemma~\ref{lem:ordered} to singleton groups.
Here $l_i(e)=2e+1$. There are at most $2^{d+h}$ index vectors.
Expanding the differences and enumerating the majority polynomials
by Boolean inversion costs $2^{O(s)}$ in total.
\end{proof}

\pa{A four-position example}
Use $V_{i,j}=v_{ji}$ and let $M_i(a,b,c)$ denote the padded
three-variable majority on those positions. For $d=h=2$ the rule gives
\[
 V_{1,1}V_{2,2}u_3u_4+
 (M_1(1,2,3)+V_{1,1}u_2u_3)V_{2,4}+
 V_{1,1}(M_2(2,3,4)+V_{2,2}u_3u_4).
\]
The first and last copies of $V_{1,1}V_{2,2}u_3u_4$ cancel.
In the middle summand the second group has moved to position four.

\section{Many old factors and few incoming positions}\label{sec:long}

We need a representation that can be used again on the next
pass. Fix the incoming bits to an arbitrary Boolean vector $x$.
We write the result $F(x,v)$ over an auxiliary binary extension
$E$ as a sum of terms
\begin{equation}\label{eq:sepform}
        c\prod_{i=1}^d\prod_{a=1}^{k_i}
                       \left(\sum_j c_{iaj}v_{ji}\right).
\end{equation}
Each linear form reads just one old slot. The integers $k_i$
and the scalars can depend on $x$ and on the summand. They are
independent of the names and values of the old bits. We call
$\sum_i k_i$ the number of output slots. A product with no factors
equals one. We require equality on Boolean inputs. Later we apply
the product identity separately to each monomial in bit variables,
even when its coefficient lies in $E$.

\subsection{The small-gap construction}

\begin{lemma}\label{lem:atom}
For $d,h\ge1$ there is an accuracy-$h$ formula on
$m=32h+4\ceil{\log d}$ positions. For each $x$ it has a
representation~\eqref{eq:sepform} with at most $d+8h$ output
slots per term. Its list size and construction cost are
$2^{O((h+\log(2d))^3)}$ over a given binary field $E$ of size at least
$(2+d+m)^4$. Bit cost has an additional polynomial factor in
$\log |E|$.
\end{lemma}
\begin{proof}
Write $\wt(a)$ for the number of binary ones in $a$ and
$|\nu|=\sum_i\nu_i$. We use a version of Ragavan's row
polynomial~\cite[Sections~5--6]{R}. The construction and its
separated weights are proved in the appendix. It gives
$R\in\F[Z_1,\ldots,Z_d]$ of degree below $2^m-1$ such that at
every Boolean $g$,
\begin{equation}\label{eq:gap}
 R(g+Z)=G+\sum_{\nu\ne0}\kappa_\nu(g) Z^\nu,\qquad
 \kappa_\nu(g)=0\quad\text{if }0<\wt(|\nu|)<h.
\end{equation}
The weight is taken after adding the exponents.

Put $K=\mathbb F_{2^m}$, take a binary basis $e_j$ of $K$ and
a binary linear functional $\pi$ fixing one. With
$Q=2^m-1$ define
\[
 \zeta=\sum_j e_j(1+u_j),\quad V_i=\sum_j e_jv_{ji},\quad
 \rho_i=\sum_j e_j(b_{ji}+g_i).
\]
As $V_i=\rho_i+\zeta g_i$, homogenization gives
\[
 F(u,v)=\pi\left(\sum_\alpha R_\alpha\zeta^{Q-|\alpha|}V^\alpha\right)
 =(1+U)G+
   \pi\left(\sum_{\nu\ne0}\kappa_\nu(g)
                  \zeta^{Q-|\nu|}\rho^\nu\right).
\]
This is a polynomial identity after substitution, with zeroth
powers equal to one. The first term uses $\zeta^Q=1+U$.
Each Frobenius power of $\zeta$ is affine in the bits.
The nonconstant terms in~\eqref{eq:gap} give $u$-degree at most
$\wt(Q-|\nu|)=m-\wt(|\nu|)\le m-h$. The extra constant $G$
is also allowed.

Here are details of the representation for fixed $u=x$.
By~\eqref{eq:row}, each row word has fewer than $h$ blanks.
Enumerate the set of blanks and one monomial of its polynomial
$M_B$. These choices cost $2^{O(h\log(2d)+h^2)}$. Each blank
uses the digits in its assigned exponent, with at most $8h$
such digits in total. Every other slot uses one digit.
For digit $r$ in slot $i$ the corresponding form is
$\sum_j e_j^{2^r}v_{ji}$. This holds because the variables are bits.

To supply the power of $\zeta$, first suppose $\zeta\ne0$.
Multiply each form by $\zeta^{-2^r}$, using $\zeta^Q=1$.
At $\zeta=0$ the polynomial vanishes. Indeed, in~\eqref{eq:row}
let
$m_0=24h+3\ceil{\log d}$. A high digit is at most
$8h+m_0-1$. The low part is below $2^{8h}$. For $d\ge2$,
\[
      |\alpha|\le d\,2^{8h+m_0-1}+2^{8h}-1 < Q .
\]
For $d=1$ there is one high digit or only the low part, again
strictly below $Q$.

Project the product of these forms coefficientwise with~\eqref{eq:interp},
using at most $1+(d+8h)(m-1)$ points in $E$. At one point the
forms now have coefficients in $E$. Independently take one term in
Proposition~\ref{prop:sep} for the row-word weight. For each nonblank
slot sum its one-digit form over all its possible digits, weighted
by the corresponding single-slot weight. This gives one linear form.
For a blank put its blank weight into the scalar, retaining its
assigned forms. Distributivity gives~\eqref{eq:sepform} with the
stated cost. Construct the internal fields of degrees $m$ and $m_0$ by
testing monic binary polynomials in fixed order for irreducibility.
For a larger common $E$ we use the same interpolation grids of
the prescribed sizes and charge polynomial bit cost per operation.
\end{proof}

\subsection{Interpolating between the two constructions}

\begin{theorem}\label{thm:intermediate}
There is an absolute constant $A$ such that, for all $d,h\ge1$,
one can attain accuracy $h$ on
\[
       m(d,h)\le A(h+\log(2d))
\]
positions. At each fixed $x$, the separated list has at most
$d+A h$ output slots per term and can be generated in
\begin{equation}\label{eq:work}
               2^{O(h+d^{3/4}h^{1/4})}
\end{equation}
field operations and binary steps, up to polynomial factors in
$d+h$ and $\log |E|$. One common field of size polynomial in an
upper bound for $d+h$ suffices.
\end{theorem}
\begin{proof}
The construction uses three cases. Fix a sufficiently large absolute
integer $R_0$ and write $r=d/h$.
\begin{enumerate}
\item If $h\le d^{1/5}$, use Lemma~\ref{lem:atom}.
\item Otherwise, if $r\le R_0$, use Lemma~\ref{lem:short} at length
$d+2h-2$. At fixed $x$ the plain factors are scalars.
\item In the remaining case put $K=\ceil{r^{11/10}}$ and
$t=\ceil{d/K}$. Split the old slots into $t$ nonempty groups
of sizes $d_i\le K$. Apply Lemma~\ref{lem:ordered} recursively,
using its maximum as the length $m(d,h)$.
\end{enumerate}
In the third case $d< h^5$, hence $h>r^{1/4}$.
In particular $K<d$, $K\le2r^{11/10}$ and
$t\le2h r^{-1/10}$ for sufficiently large $R_0$.
Lengths are computed before listing terms. Tabulate them in increasing
order of $d$, computing each maximum by dynamic programming over the
groups and the total index used. This costs polynomial time. Roots
and rational powers used to choose the parameters can be compared
by integer arithmetic.

For a term in the recursion choose the indices $e_i$, then one
nonzero branch of each difference. The child accuracies $h_i$
obey
\begin{equation}\label{eq:budget}
   1\le h_i\le e_i+1,\qquad
   \sum_i h_i\le h+t\le h(1+2r^{-1/10}).
\end{equation}
For the length bound choose the longer branch of each difference
even if it is the second branch. The same budget inequality
holds. Every child
that recurses has ratio
\[
       r_i=d_i/h_i < d_i^{4/5}\le (2r^{11/10})^{4/5}
                             \le r^{9/10}.
\]

\pa{Length and slots}
Consider the tree of recursive calls for one choice of the
indices and branches at each node. At an internal node of ratio
$r$ the total budget of its children grows by at most the factor
in~\eqref{eq:budget}. The product of these factors on any path is
bounded by an absolute constant. Indeed, listing the internal ratios
backwards gives $r\ge R_0^{(10/9)^j}$ at distance $j$ from the
last internal node. Hence the sum of $r^{-1/10}$ is bounded. Applying
this path bound to the maximum ratio of total leaf budget to root
budget shows $\sum_{\rm leaves}h_i=O(h)$.

Each leaf costs $O(h_i+\log(2d_i))$ positions. For a nonleaf root,
charge the logarithms of its descendant leaves to their immediate
parents. At one parent this charge is at most
$O(t\log(2K))=O(h r^{-1/10}\log(2r))$ in the parent's parameters.
The same path bound applies since
$\sum_j r_j^{-1/10}\log(2r_j)$ is uniformly bounded along a path.
More explicitly, at a node the charge divided by its budget is at
most its own normalized charge plus $1+2r^{-1/10}$ times the
largest normalized child charge. Iterating gives the desired
$O(h)$ total. A root that is a leaf has the stated additional
$O(\log(2d))$ cost. The number of output slots at a leaf is
$d_i+O(h_i)$, and $\sum d_i=d$. Padding contributes scalars only.

\pa{Work}
A node makes at most $2^{O(h+t)}$ choices of the index vector and
branches, since the vector count is $\binom{h+t-1}{t}$.
Product lists concatenate on disjoint old slots. Their sizes
multiply. One can count generation work in the same way by
enumerating all choices and their Cartesian products, retaining
zero terms if necessary. For each complete tree the remaining
overhead is polynomial, since it has at most $d$ leaves and
every internal node has at least two children.

For clarity, the following induction bounds the logarithm of the
number of choices, including the work lists at the leaves.
A leaf of the first type costs $O(d^{3/5})$, since
$(d^{1/5}+\log(2d))^3=O(d^{3/5})$. A leaf of the second type
costs $O_{R_0}(h)$. At an internal node all leaf children together
cost at most
\[
           O(tK^{3/5})+O_{R_0}(h)=O_{R_0}(h r^{14/25}).
\]
If every internal child costs at most $C h_i r_i^{3/4}$, their
total is bounded by
$C h(1+2r^{-1/10})r^{27/40}$. This is at most
$C h r^{3/4}/2$ on increasing $R_0$ first. Choose $C$ large
enough to absorb the leaf children and the node's own choices.
This proves~\eqref{eq:work}. Increasing the common constant $A$
gives both asserted size bounds.
\end{proof}

\section{From a product to a sum of local answers}\label{sec:pass}

We first describe one pass. It applies to one current product $G$
of $d$ old query bits and a product $U$ of $s$ incoming bits.
All slots are ordered and may repeat the same bit. All identities
are first proved on distinct variables and then specialized.
A repeated use of a query coordinate therefore needs no new
copy of that coordinate.

\pa{The two outputs}
Choose an accuracy-$h$ formula $F$ fitting the $s$ slots and pad
it to length $s$. The incoming output is $F(u,v)$.
The old output, with the incoming bits retained as indeterminates, is
\begin{equation}\label{eq:pass}
     GU+F(u,b+ug^\top)
       =\sum_{|T|\le s-h} u^T B_T(g,b).
\end{equation}
Here $u^T=\prod_{j\in T}u_j$. The high coefficients vanish by
accuracy. For the low ones Boolean inversion gives
\[
      B_T(g,b)=\sum_{S\subseteq T}
                     F(\ind_S,b+\ind_S g^\top).
\]
The full product $GU$ vanishes on these inputs.
For the incoming output use the same inversion with $v$ held fixed,
over all $T\subseteq[s]$. Thus
$GU=F(u,v)+\sum_T u^T B_T(g,b)$ with the two parties' actual masks.

\pa{The two implementations}
For Lemma~\ref{lem:short} it suffices to list the explicit words
for the incoming output. In each word substitute $b_{ji}+u_jg_i$
and keep only monomials of incoming degree at most $s-h$ for
the old output. Lower terms are unaffected by the discarded terms,
even after specializing repeated coordinates, since the discarded
sum cancels before specialization. Each output has at most $s$
local factors per monomial. Listing both costs $2^{O(s)}$.

For Theorem~\ref{thm:intermediate} we use inversion. In a
summand~\eqref{eq:sepform} replace each $v_{ji}$ by
$b_{ji}+\ind[j\in S]g_i$ on the old side. On the incoming side
retain $v_{ji}$ and append the $u$ slots in $T$. Thus each list
entry specifies a scalar, a fixed number of linear forms for each
input slot, and possibly some new incoming factors. All descendants of one old slot therefore depend on its name
and on the fixed incoming names. The old side has
at most $d+Ah$ local slots and the incoming side at most $d+Ah+s$.
The total number of entries and their generation work are bounded by
\begin{equation}\label{eq:passcost}
                   2^{O(s+d^{3/4}s^{1/4})}
\end{equation}
up to polynomial factors, including the $3^s$ inversion choices.
We do not expand the linear forms when listing the entries.

\pa{How the client supplies masks}
At a pass with endpoints $i,j$, let $q_i$ be the current
query of the old server. The incoming list $U_j$ is fixed by
the initial string of server $j$. For each old label $a$ and
incoming label $l$ the client appends the independent uniform
bit $b_{l,a}$ to $q_i$ and the bit
\[
                b_{l,a}+(U_j)_l\,g_a(q_i)
\]
to $q_j$. In the first part of the construction $g_a$ can be
a short product of coordinates. The client then also appends the
value of each such product as one new coordinate of $q_i$.
In the second part each old label is already a single coordinate. All pairs of labels are included for every scheduled
pass. We use a single array for all records and all summands.
The dimensions, order and endpoints of the passes are public.

\begin{lemma}\label{lem:privacy}
For any coalition the distribution of its final queries can be
sampled from its initial strings alone. This holds for any fixed
sequence of these passes in either direction between the servers.
\end{lemma}
\begin{proof}
Process the passes in order. If both endpoints are visible, sample
the fresh pads and compute the masked bits from the visible queries.
Any appended product table at a visible old endpoint is computed
locally from its current query.
If only the old endpoint is visible, append fresh pads. If only
the incoming endpoint is visible, condition on the entire past,
including the hidden queries. The masked vector is then a fixed
translate of fresh uniform bits, so append a fresh uniform vector.
If neither endpoint is visible, do nothing. At every step this
gives the correct conditional law given the visible past. The
images of earlier hidden pads in a later pass are covered by the
same conditioning argument.
\end{proof}

\section{Keeping the record dependence local}\label{sec:local}

Set $w=\ceil{\log n}$, choose a block width $B$ and let
$L=\ceil{w/B}$. Pad addresses to $W=BL$ bits and extend the
database by zero. We choose a small constant $\eta>0$ first
and then a sufficiently large constant $B$. Both depend only on
$p$ and $\eps$. We work for sufficiently large $n$. For the
finitely many smaller lengths one server returns the full database
on an empty query.

\subsection{The initial products}

For the block argument of~\cite{Z}, fix a uniform one-round $p$-server
binary PIR on $B$ address bits with perfect correctness and perfect
$(p-1)$-privacy. Each query specifies a linear answer map with
$a=a_p(B)$ output bits. Decoding is linear and $\log a=o(B)$. We can take
Ragavan's protocol~\cite[Theorem~8.8]{R}, for which
$\log a=O_p(\log^{1+\ceil{\log p}}(2+B))$, or the basic protocol
of~\cite{Z} with $\log a=O_p(\log^2(2+B))$. Fix one such family
before choosing $B$ and $\eta$. All computations for one block
then have constant cost as a function of $n$.

Run independent copies for the $L$ blocks of the target $\alpha$.
Let $A_{b,i,m}(z_b)$ be the answer at coordinate $m$ of server $i$
on the unit database at $z_b$, evaluated using its query for block
$b$. The client can tabulate this bit for all $2^B$ words.
Let $c_{b,i,m}$ be the decoding bit. Share it as the XOR of $p$
fresh bits $\gamma_{b,i,m,k}$ uniformly conditioned on the sum.
Server $k$ gets its shares, its own inner queries and its own
unit-answer tables. This is its initial string, with $U_k$
the list of its table entries and shares. Its length is $O_{p,B}(L)$.
Any $p-1$ initial strings hide the target. Their tables are local
functions of the inner queries and their coefficient shares are
uniform even conditional on all inner executions.

Inner correctness gives, for each record $z$,
\begin{equation}\label{eq:init}
 [z=\alpha]=
 \prod_{b=1}^L
       \left(\sum_{i,m,k}
               A_{b,i,m}(z_b)\,\gamma_{b,i,m,k}\right).
\end{equation}
Expand it into at most $(p^2a)^L$ products. A product has at most
$2L$ slots for each server. Each slot names a coordinate using at
most one block of the record. The slot name is public given the
record and the term. The value is a query bit.

\subsection{The first passes}

Process the servers in order. Begin with the first server's
product. At any point one server owns the current local product.
Other factors are either waiting for their first insertion or have
already been set aside. To insert $j$, take its initial product
as the incoming one. If it has at most $\eta L$ factors, set it
aside immediately. Otherwise apply the following pass to the
current owner's product and the incoming product.

Suppose $s>\eta L$, and let $d\le2L$ be the current local length.
Group the old slots into at most $\floor{s/2}$ products of size
at most $K_0=\ceil{8/\eta}$. For $\eta L\ge12$ this is possible
since $\floor{s/2}\ge s/3$. If the old product is empty take
a single constant one. The client supplies the table of all
ordered products of up to $K_0$ coordinates, including the empty
product, to the old server. Each product is one slot for this pass
and is available as one query bit in all future passes. The client
supplies masks for every entry in the table.
Take $h=\floor{s/4}$ in Lemma~\ref{lem:short}.
The required length is at most $s$. Use the explicit implementation
of Section~\ref{sec:pass}.

Each incoming summand now belongs to $j$, completing this insertion
on that branch. An old summand stays with its owner and has at most
$s-h$ incoming factors left. Continue on it until at most $\eta L$
remain and set those aside. The first passes never give more than
$s\le2L$ local slots to either owner. The number of passes on a
branch in one insertion is at most a constant $C_\eta$, since
$s-h\le 7s/8$ for $s\ge8$. Empty products can always be retained.

After all insertions we have a sum of terms
\begin{equation}\label{eq:deferred}
                  G(q_i,z)\prod_{j\in I} U^{(j)}(z).
\end{equation}
Here $G$ is a product of at most $2L$ transmitted bits,
each $U^{(j)}$ is a product of at most $\eta L$ entries
of $U_j$, and $i\notin I$. The indices in $I$ are distinct.
Indeed a server that sets aside a product does not become the
owner during its insertion, and later first insertions can change
the owner only to the new server.

Two bounds will be used below. The number of terms including the
initial expansion is at most
\begin{equation}\label{eq:early}
                (p^2a)^L 2^{O_{p,\eta}(L)} .
\end{equation}
The constant in the exponent is independent of $B$.
Also, each slot name in $G$ depends on a set of at most
$K_1= (K_0+1)^{p C_\eta+1}$ record blocks. This follows by
taking the union of the old supports and the one incoming support
whenever a mask or pad is named. The sets can be found from
the public choices alone. They may overlap.

\subsection{The remaining passes}

For a term~\eqref{eq:deferred} let $V$ be the union of the blocks
read by its set-aside products. Enumerate every assignment $\beta$
on $V$. There are at most $2^{p\eta BL}$ assignments. On the slice
$z|_V=\beta$ all the incoming coordinate names for these products
are fixed. Their values are still private query bits.

Insert the remaining products in increasing order, using only
single-coordinate old labels in the mask arrays. In each insertion
the incoming summands switch owners and the old summands continue
as before. Any remaining incoming server is distinct from the
current owner. Stop this time at $s<H$, where
$H=C_p\ceil{\log(2+w)}$ and $C_p$ is sufficiently large.
Record the remaining list of names as a client coefficient and
remove it from the product. A branch that switches owners records
an empty list. Use
\[
                   h=\floor{s/(2A)}
\]
in Theorem~\ref{thm:intermediate}, increasing $A$ to an integer
at least two. The old slot count increases by at most $Ah$ on a
continuing branch and by at most $Ah+s$ on a terminating branch.
Along an insertion the sum of the $h$'s is at most its starting
length, since every nonterminal step reduces $s$ by at least $h$
and the last $h$ is at most the remaining $s$. Thus $d\le
(2+p(A+1))L$ everywhere. Choosing $C_p$ large enough gives
$A\log(2d)\le s/2$ and $h\ge s/(4A)$ whenever a pass is
needed. If $d=0$ the incoming server can take the product directly.

There are $O(J)$ passes in each insertion. Since $s$ decreases
geometrically and $d=O_p(L)$, the logarithmic cost of all the
list choices on a path is at most
\begin{equation}\label{eq:sum}
   O_p\left(\sum_{\rm passes}
         \big(s+L^{3/4}s^{1/4}\big)\right)=O_p(L).
\end{equation}
Here and below the absolute construction constants are absorbed
into the $O$ notation. Polynomial overhead per pass contributes
$O_p(J^2)$ to this logarithm. These path bounds also bound the
logarithm of the leaf count, by taking at each node the number of
children times the largest child subtree size.

\pa{Client cost and indexing}
Fix the pass schedule for all terms in advance. Reserve one array
for each possible ordered pair of distinct endpoints at each
pass number of each insertion, with the indicated maximum number
of passes. Use the queries at the start of each pass to define
all its arrays. Unused arrays may be ignored. At first, queries
have polynomial length in $w$, since $B$ is fixed. Raising this
length to a constant power a constant number of times still gives
polynomial length. In the remaining passes the incoming list always
has size $O_{p,B}(L)$. Thus the maximum query length grows by a
factor at most $1+O_{p,B}(L)$ in each of $O_p(J)$ steps.
Its final length and the work to form it are $2^{O_{p,B,\eta}(J^2)}$.
The client never needs the terms~\eqref{eq:deferred} or their slices.

Use one answer coordinate per owner and tuple of $p$ lists of
length below $H$, the $j$th drawn from the initial list $U_j$.
Unused lists are empty. The number of such coordinates is also
$2^{O_{p,B,\eta}(J^2)}$. For each coordinate the client multiplies
the indicated bits and uses the result as its decoding coefficient.
All record-dependent choices are reflected in the coordinate names
routed to by the servers. Lemma~\ref{lem:privacy} proves privacy,
since the fixed schedule is independent of both records and target.
The client sends each completed query in a single message.

In fact the logarithm of the communication and client time is at most
$O_p(J^2)+O_{p,\eps}(J)$. Before the remaining passes the logarithm
is $O_{p,\eps}(J)$. Each subsequent pass adds at most
$J+O_{p,\eps}(1)$, and there are $O_p(J)$ such passes. Likewise
each of $O_p(J)$ entries in a client index takes at most
$J+O_{p,\eps}(1)$ bits. This gives a leading constant independent
of $\eps$ for sufficiently large $n$.

\section{Answering without a scan}\label{sec:probe}

The lists describe the algebra, but expanding all the linear
forms in~\eqref{eq:sepform} would spoil the time bound.
We apply the ordered-list evaluation of~\cite[Appendix~A.3]{BPP}
to one complete choice of list entries. We track the record
positions used by each resulting function.

\begin{lemma}\label{lem:trees}
Fix a term~\eqref{eq:deferred}, a slice $\beta$, and one branch
of the remaining passes, including the inversion subsets and one
separated summand at each step. Its contribution is a scalar in
$E$ times a product of at most $O_p(L)$ functions into $E$.
Each function reads at most $K_1$ record blocks. On a fixed
query of the final owner all the functions can be tabulated
in $2^{O_{p,B,\eta}(J^2)}$ time, in addition to generating
the chosen lists.
\end{lemma}
\begin{proof}
Give each slot in $G$ its own root. An occurrence of a linear
form in~\eqref{eq:sepform} becomes a child of the old slot to
which it refers. The transition from a parent coordinate name $a$
to one child is a weighted sum over new names $a'$. On the
incoming branch these are names of masked bits $v_{l,a}$. On
the old branch they are names of pads $b_{l,a}$ and possibly
the old name $a$. The index $l$ is fixed by the slice. Extra
incoming factors $u_j$ from inversion become new roots with
fixed names. There are at most $p\eta L$ such roots, since
they arise only on a change of owner. No subsequent pass joins
two parents, because only single-coordinate masks are used here.

To justify these rules, expand the old expression formally as
a sum of weighted tuples of bit names. Apply~\eqref{eq:pass}
to each tuple, treating the occurrences separately. The list
choice and child counts are independent of the actual names.
The coefficient of a tuple of child choices is the product of
the weights on its edges times the scalar of the entry. This
is exactly the distributive expansion of~\eqref{eq:sepform}.
This argument never applies the Boolean identity to a field-valued
linear combination. It applies it to individual bit tuples.
If a name is repeated in a tuple, specialize to the same bit after
the identity. If one parent has several children, they all use
the same parent name.

Now sum over the internal names from the leaves up. A terminal
slot at name $a$ has value the bit there in the final owner's
query. For an internal slot $i$ compute
\begin{equation}\label{eq:bottom}
          f_i(a)=\prod_{c\text{ child of }i}
                    \left(\sum_{a'} w_{ic}(a,a') f_c(a')\right).
\end{equation}
A slot discarded by a substitution with zero output slots gives
the empty product one. Such a slot is distinguished from a terminal
slot of the final query. All weights and name transitions are public.
Even when ownership changes, the earlier query values are never
needed. Induction on the tree proves that the root value sums all
choices below it. Multiplying root values and the fixed list scalars
gives the branch contribution.

A root's only remaining dependence on the record is its initial
name, determined by at most $K_1$ blocks. Compute~\eqref{eq:bottom}
for every possible name at every slot. There are $O_p(LJ+L)$ slots
over the successive stages and at most $2^{O_{p,B,\eta}(J^2)}$
names per slot. Even dense transitions fit the asserted bound.
Each root has at most $2^{BK_1}$ table entries, a constant.
\end{proof}

\subsection{Returning to bits}

An $E$-valued table entry could require $\Theta(J)$ bits.
Storing one lookup for every tuple of such tables would give
a superpolynomial bound. We use interpolation to reduce the
field before tabulation, following~\cite[Lemma~9.10]{R}.

\begin{lemma}\label{lem:fields}
Let $D\ge1$ be a power of two. For $D$ functions $f_i$ with
values in a binary extension of degree at most $C(1+\log D)$,
and a binary linear functional $\psi$, the bit
$\psi(\prod_i f_i)$ is the XOR of $2^{O_C(D)}$ products of
$D$ Boolean functions. Each new function depends only on the
corresponding old value. The choices and maps can be listed in
$2^{O_C(D)}$ time.
\end{lemma}
\begin{proof}
Use a binary tree of height $j=\log D$. At height $k$ use
a field of degree $C'(k+1)$ with a sufficiently large fixed
integer $C'\ge C$, using the given field at the root.
At an internal node split the product into two halves $x,y$.
In a binary basis $e_a$ with coordinates $\chi_a$ use
\[
                    \psi(xy)=\sum_a\chi_a(x)\psi(e_a y).
\]
For each half apply~\eqref{eq:interp} to the product of its
$2^{k-1}$ inputs, using the field of degree $C'k$ for the
interpolation points. Its size exceeds $2^{k-1}C'(k+1)+1$.
The interpolated result is a bit in that field. Apply any
binary linear projection fixing one and absorb each weight
into the new functional. This gives independent coordinate
maps and one functional for each child. At height zero the
functional gives a Boolean function. The logarithm of the
number of choices at a node is $O_C(k+1)$ and
$\sum_{k=1}^j 2^{j-k}(k+1)=O(D)$. The grids and maps can be
constructed within this time by elementary field arithmetic.
\end{proof}

Take one common $E$ of size polynomial in $2+L$ large enough for
all uses of Lemma~\ref{lem:atom}. Find its defining polynomial
once by exhaustive search in time polynomial in $2+L$. Pad the root list by constant
ones to a power of two between $C_p'(L+1)$ and $2C_p'(L+1)$
for a suitable $C_p'$. Absorb the branch scalar into a binary
projection of $E$ fixing one and apply Lemma~\ref{lem:fields}.
The intended sum of the contributions in each answer coordinate
is evaluated by applying the same projection to its summands.
The client weights are bits, so projection commutes with decoding.

\subsection{Preprocessing and the final bounds}

Let $\lambda$ consist of all public choices, including the initial
term, the first passes, the slice, the remaining list choices and
the field reductions. Associate to it its owner and destination
answer coordinate. For its $D$ Boolean functions let $S_i$
be their record supports, each a set of at most $K_1$ blocks.
Remove the fixed blocks of the slice from the supports.
For every tuple of Boolean truth tables $T_i$ on the $S_i$,
store the single bit
\begin{equation}\label{eq:store}
     P[\lambda,T_1,\ldots,T_D]=
       \sum_{z:\ z|_V=\beta} x_z\prod_{i=1}^D T_i(z|_{S_i}),
\end{equation}
where $x$ is the padded database. There is no disjointness
requirement on the supports. The table address within a label
uses at most $D2^{BK_1}=O_{p,B,\eta}(w)$ bits.
Equation~\eqref{eq:store} is linear in the database and every entry
can be computed by scanning the $2^W$ padded records.

For each of its labels the owner computes the truth tables
from its query as in Lemmas~\ref{lem:trees} and~\ref{lem:fields}.
It reads~\eqref{eq:store} at their concatenation, and XORs
the bit into its fixed destination. Addresses depend on the query
and the label alone. The XOR circuit on the probed bits is fixed
before seeing the query. Public lists can be enumerated in a fixed
order, storing their offsets or using uniform padding for each
table. Even enumeration of all labels online fits the bound below.

For any record $z$ exactly one slice of each term includes $z$.
Summing over the labels within that slice implements the product
identities on this record, by Lemma~\ref{lem:trees} and linearity
of projection. The client coefficients restore precisely the omitted
short products. Thus the coefficient of $x_z$ after decoding is
the bit in~\eqref{eq:init}. This proves correctness.

Finally, combine~\eqref{eq:early}, the cost of the slices,
\eqref{eq:sum} and Lemma~\ref{lem:fields}. The logarithm of the
label count, and of the time to generate all lists and probe
addresses including the final XORs, is at most
\begin{equation}\label{eq:final}
 p\eta BL + L\big(\log a_p(B)+C_{p,\eta}''\big)
                         + O_{p,B,\eta}(J^2).
\end{equation}
Here $C_{p,\eta}''$ is independent of $B$. In particular, neither
the cost of naming a query entry nor the truth-table length is
charged as a separate choice per slot. The former is paid by the
sums in~\eqref{eq:bottom}. The latter affects the storage exponent
and polynomial work per label. Even routing to every answer
coordinate per label costs only the last term in~\eqref{eq:final}.

Choose dyadic $\eta$ with $p\eta<\eps/4$ and then a fixed $B$
such that $(\log a_p(B)+C_{p,\eta}'')/B<\eps/4$. This is
possible since $\log a_p(B)=o(B)$.
Since $BL=w+O(B)$ and $J^2=o(w)$, the online time is
$O_{p,\eps}(n^\eps)$. There are polynomially many labels,
polynomially many table tuples per label and polynomial work per
stored bit. The client bound and privacy were established in
Section~\ref{sec:local}. This proves Theorem~\ref{thm:main}.
\hfill$\square$

\section{The storage exponent for two servers}\label{sec:quant}

In Section~\ref{sec:probe} a probe address contains complete truth
tables. For two servers we can index a stored bit by the inputs to
small polynomials. Ragavan's fast protocol uses a gap-one
reduction to keep the query inputs separate~\cite[Section~9.1]{R}.
The sharper communication bound uses larger gaps and can split a
single input into several factors. We give each occurrence its own
slot so that all its descendants refer to one original index.
With this convention we can evaluate the finer row polynomial
recursively. The schedule lets us stop at any sufficiently large
constant height while keeping the queries and answer maps fixed.

Let $\Lambda>2$ solve $2^{\Lambda-1}(\Lambda-1)^{\Lambda-1}=\Lambda^\Lambda$.
Put
\[
  A=7+\Lambda,\qquad \rho=1-1/A,\qquad
  \gamma=1/\log(1/\rho),\qquad c_*=\gamma/2<3.777 .
\]
These are the constants in Ragavan's sharper bound for ordinary
two-server PIR~\cite[Theorem~5.23]{R}. We first give the
representation property needed for fast evaluation at this slope.

\subsection{A row polynomial with separated weights}

\begin{lemma}\label{lem:fine}
For $D,h\ge1$ and $P=h+\ceil{\log(2D)}$, a row polynomial $R$
satisfying~\eqref{eq:gap} can be chosen with
$\log\deg R\le Ah+3\log D$. For $h\ge2$ it has the
form~\eqref{eq:row}, with $\ell\le8h$ low digit positions
and $m_0=O(P)$ high digit positions. Each word of nonzero weight
uses fewer than $h$ blanks. In each monomial of the blank polynomial
each low digit occurs at most once across all variables. The binary
word weights have a representation~\eqref{eq:separate}
of size at most $2^{O(P^4)}$, constructible in that many field operations
and binary steps, with polynomial bit overhead in the field degree.
Any binary extension of size at least $(2+D+P)^4$ suffices.
For $h=1$ use $\prod_i Z_i$.
\end{lemma}

\begin{proof}
We use the finer row polynomial of~\cite[Theorem~6.22]{R}.
We specify the properties used from that construction and prove
the separation bound. Its low polynomial uses
$\ell=\ceil{\Lambda h}+h-1$ binary copies,
with degree at most one in each copy. Substituting the Frobenius
power $2^r$ in copy $r$ gives the digit property.
On fewer than $h$ rows we can find such a polynomial in
$2^{O(h^2)}$ time. Solve for its multilinear coefficients,
requiring the value to be the product of the common row bits
whenever all but at most $h-1$ copies equal that row vector.
There are $O(h^2)$ input bits. The small-row construction
in~\cite[Lemmas~6.23--6.26]{R} proves consistency and the gap. Use $1$
on the empty set of rows.

For the high powers use the identity of~\cite[Corollary~6.37]{R}
in dimension $m_0=2\ceil{\log(36D/5)}+6h-13$.
It gives~\eqref{eq:ev} with at most $h-1$ detecting
forms. The trace construction~\eqref{eq:weights} therefore applies
unchanged. The degree bound follows from
$\ell+\log D+m_0-1<Ah+3\log D$ as in~\cite{R}.
We must encode the choices of the finer interpolation tree
by counts as in Appendix~\ref{sec:counts}. At a split the
direction depends on the whole tuple of forms.

\pa{Choosing a direction by counts}
Use the notation of Appendix~\ref{sec:counts}. At a difference of
direction $w$, the count $U$ of detectors determines the flag level $p$
and a power of two $d_0$ by~\cite[Lemma~6.33]{R}.
In quotient round $a$, starting at $a=0$, take
$\nu=2\ceil{\log(36D/5)}+5a$ and let $M$ be the least power of two
at least $U$. For $U\ge2$ take $(p,d_0)=(\nu-2\log M,M/2)$ if
$36U>23M$, and $(\nu-2\log M+1,M/4)$ otherwise.
We use the finer split, chain, leaf and quotient estimates of~\cite[Lemmas~6.30--6.36]{R}.
They give strictly increasing levels within a round, at least
one detector in $E_p$, and validity of a split with any direction
$v\in E_p^\perp\setminus E_{p+1}^\perp$ detected by at most
the average number of forms on this coset. In particular at least
$d_0$ detectors of $w$ miss $v$.

Parametrize the coset by a fixed affine basis and set its free bits
in order. At each bit take the value with smaller conditional mean
number of detections, choosing zero on a tie. The final count is
at most the initial average. On either slice each active form
contributes $0,1/2$ or $1$ to the mean, according as it is
zero, nonconstant or one there. Record the two doubled totals.
They lie in $[0,2D]$ and each is a sum of locally computable
integers. Thus $O(m_0)$ count constraints suffice to specify $v$.
The tie rule fixes a unique direction for each tuple, so the
counting introduces no extra multiplicity. Take a fixed $\eta\in E_{p+1}\setminus E_p$
and the first basis element $\xi$ of $E_p$ detecting $w$. Then
$\mu=\eta+\eta(w)\xi$ satisfies $\mu(w)=0$ and $\mu(v)=1$.

\pa{The shell and the quotient}
Call a slot eligible if its form detects $w$ and misses $v$.
Record the number $r$ of eligible slots and the endpoint of the
prefix containing the first $\min(r,2d_0-1)$ of them, with the
endpoint itself eligible. The shell identity of~\cite[Lemma~6.29]{R} on
$2d_0-1$ variables uses all points of weight $d_0$ and all
coefficients of degree $d_0$. Restrict to the eligible prefix,
appending unused variables if it is short. A coefficient child
replaces $d_0$ selected eligible forms by $\mu$. An evaluation
child adds $\mu$ on $b$ selected eligible slots and takes either
difference through $x+v$, for endpoints $x,y$. Its multiplicity is
\[
       \binom{\max(0,2d_0-1-r)}{d_0-b}\pmod2 ,
\]
counting the choices on the unused variables. Coefficients using an
unused variable vanish. With the child type and $b$ fixed, prefix
membership and selection require only the local tests and counts
of Appendix~\ref{sec:counts}. At a terminal difference record the
frozen slot if any and the choice of lift. The quotient and pullback
of each remaining form are local as before.

There are at most $m_0$ splits per round and $h-1$ rounds. Hence
there are $O(P^3)$ counts and $O(P^4)$ bits per description.
For a fixed description each slot has $2^{O(P^2)}$ local histories.
Every consistent tuple of histories gives exactly the indicated
branch, with the shell multiplicity above, and conversely.
Apply the proof of Proposition~\ref{prop:sep} with count exponents
at most $2D$ instead of $D$. An interpolation grid of size $2D+1$
per count suffices, giving the claimed cost.
\end{proof}

\subsection{The design and the public schedule}

At height $i$ we have $w_i=2^i-1$ positions. Let $j\ge1$ be least
with $2^{w_j}\ge n$, so $j=J+O(1)$. Pad the database by zeros.
Write $[w]=\{1,\ldots,w\}$. For bits $\lambda_1,\ldots,\lambda_{w_i}$ put
$\lambda^a=\prod_{p\in a}\lambda_p$. A design satisfies
\begin{equation}\label{eq:twoDesign}
 F(\lambda,Y+\Delta(\lambda))+F(\lambda,Y)=\lambda^{[w_i]},
       \qquad \Delta_u(\lambda)=\lambda^u .
\end{equation}
Use a binary formal representative
\begin{equation}\label{eq:orderedSlots}
 F=\sum_a\lambda^a f_a(X),\qquad
 f_a(X)=\sum_{\vec u} c_{a,\vec u}\prod_{k=1}^D X_{k,u_k}.
\end{equation}
Each slot supplies one variable. A dummy index $*$ is allowed.
The identity~\eqref{eq:twoDesign} is required only at the Boolean
specialization $X_{k,u}=Y_u$ and $X_{k,*}=1$. In a formal
coefficient distinct slots are independent even if their indices agree.

\pa{Queries and answers}
For each allowed query index $u$ the client samples an independent
uniform table $\mathcal T_u:\{0,1\}^u\to\F$. To retrieve $\alpha$
it sends these tables to one server and flips the bit at $\alpha|_u$
in every table for the other. Each marginal is uniform. For record $z$
write $X(\mathcal T,z)_{k,u}=\mathcal T_u(z|_u)$ and $X(\mathcal T,z)_{k,*}=1$. The server
holding $\mathcal T$ returns, for every set $a$ up to the answer cap and every
$\beta\in\{0,1\}^a$,
\begin{equation}\label{eq:twoAnswer}
     \sum_{z:\ z|_a=\beta} x_z f_a(X(\mathcal T,z)).
\end{equation}
The client XORs the entries at $\beta=\alpha|_a$ for both servers.
For a fixed $z$ put $\lambda_p=\ind[z_p=\alpha_p]$. The flip at
$z|_u$ is exactly $\lambda^u$, so~\eqref{eq:twoDesign} gives coefficient
$\ind[z=\alpha]$ on $x_z$. This is the design protocol
of~\cite[Theorem~4.5]{R}.

\pa{Lifts and passes}
Start at height one with $Y_{\{1\}}$, one slot and answer cap $T=0$.
At height $i\ge2$ set $m=w_{i-1}$. For each pivot $p$ on the cycle
of length $2m+1$ let $G_p$ be a copy of the preceding design on
the next $m$ positions. Use Ragavan's cycle lift~\cite[Lemma~4.7]{R}
$\sum_p \lambda_p G_pG_{p+m}$ with disjoint ordered slots for the
two factors. Under the shift write $d_p$ for the product of the
$\lambda$'s on the interval of $G_p$. The mixed terms cancel since
$\lambda_p d_{p+m}=\lambda_{p-m}d_{p-m}$, with subscripts read cyclically. The $2m+1$ pure shift
terms are all the required product. Thus the lift preserves the
identity and replaces $(D,T)$ by $(2D,2T+1)$.

We adapt the schedule of~\cite[Definition~5.15]{R} to the ordered
slots, keeping every prefix available as a stopping point.
Set $M_i=3i+64$ and $B_i=\max(i^2,M_i)$. While $T>B_i$ reduce
the cap by a pass
\begin{equation}\label{eq:capRule}
    g=\ceil{(T-M_i)/A},\qquad (D,T)\longmapsto (D+8g,T-g).
\end{equation}
At the root alone continue to $T\le M_j$. The rule is effective.
For $r/h>2$, comparison with $\Lambda$ reduces to comparing
$2^{r-h}(r-h)^{r-h}h^h$ with $r^r$, by monotonicity of the ratio
defining $\Lambda$. A pass preserves $D+8T$ and a lift doubles it
and adds eight. Thus throughout height $i$,
\begin{equation}\label{eq:slotsCap}
 D+8T=9\cdot 2^{i-1}-8<5\cdot 2^i.
\end{equation}

We use the lowering of~\cite[Proposition~5.7]{R} on the Boolean
diagonal. Keep each answer set of
size at most $T'=T-g$. For a larger set $a$ of size $s$ use gap
$h=s-T'$. Then $Ah+3\ceil{\log D}+4\le s$, since this holds
at $s=T$ by~\eqref{eq:capRule}--\eqref{eq:slotsCap}, and
$s-A(s-T')$ increases as $s$ decreases. For each monomial in $f_a$
use $g_k=Y_{u_k}$, $b_{pk}=Y_{u_k+p}$, with
$u+p=u\cup\{p\}$, $*+p=*$ and $Y_*=1$.
The bits $b_{pk}+\lambda_p g_k$ are invariant under the shift.
Apply the homogenization in Lemma~\ref{lem:atom} on all $s$ positions
using Lemma~\ref{lem:fine}. The row degree is strictly below $2^s-1$.
Adding the invariant expression cancels the leading monomial and
leaves degree at most $s-h=T'$ in $\lambda$. In particular each
new answer set is contained in $a$. With $(e_p)_{p\in a}$ a binary
basis of $K=\mathbb F_{2^s}$ and $\pi_K$ a binary linear projection
fixing one, the new coefficient at $b\subseteq a$, $|b|\le T'$, is
the sum over $S\subseteq b$ of
\begin{equation}\label{eq:twoLow}
 \pi_K R\left(\left(
       \sum_{p\in a}\frac{e_p}{\zeta_S}
          (Y_{u_k+p}+\ind[p\in S]Y_{u_k})\right)_k\right),
 \qquad \zeta_S=\sum_{p\in a\setminus S}e_p .
\end{equation}
Indeed Boolean inversion uses only proper subsets $S$, where
$\zeta_S\ne0$ and the original monomial vanishes. The identity holds for each original bit tuple, including
repeated indices. Each index either stays fixed or gains one position.

\pa{Counting the dictionaries}
Let $\nu_i$ count passes at height $i$ before the final reductions
at the root. For $U=T+1$ a lift doubles $U$. Whenever $T>B_i$,
\[
 \rho T<T',\qquad U'\le\rho U+(M_i+1)/A
                       \le\rho(1+O(1/i))U .
\]
There are $O(1)$ passes per height since an initial cap is at most
$2B_{i-1}+1$ and the contraction is bounded away from one for large
$i$. For $2\le k\le j$ put $N_k=\sum_{i=k}^j\nu_i$. If $l\ge k$
is the last height with a pass before final reductions, the value
$U_l$ after its last such pass satisfies
\[
  \rho l^2<U_l\le (B_{k-1}+1)2^{l-k+1}\rho^{N_k}
                            \exp\left(O\left(\sum_{i=k}^l 1/i\right)\right).
\]
Taking logarithms gives $N_k\le\gamma(j-k+1)+O(1+\log(j/k))$,
also true for an empty suffix. Hence $\sum_{i=2}^j i\nu_i
=2N_2+\sum_{k=3}^j N_k\le c_*j^2+O(j\log(j+1))$.
The final positive excess over $M_j$ shrinks by a factor at most
$\rho$ per pass and therefore needs $O(\log(j+1))$ further passes.

Start with the single index $\{1\}$. Use the family of indices
generated by the lift and by allowing
every single-position addition at a pass, including the option
to add nothing. Each index has $O(j)$ positions.
As in Ragavan's rotation lemma~\cite[Lemma~5.19]{R}, a lift
multiplies the number of rotation classes by at most the maximum
of one and the index size. Indeed, cutting a cyclically ordered set
to place it in the longer cycle omits one of its cyclic gaps.
A pass multiplies the count by at most $1+w_i=2^i$.
Counting all rotations and assignments, the number $Q_i$ of bits
of query tables at height $i$ satisfies
\begin{equation}\label{eq:queryCost}
       \log Q_i\le c_* i^2+O(i\log(i+1)).
\end{equation}
Apply the same suffix bound with top height $i$ for every prefix.
The estimate holds both before and after final reductions.
The root answer table has at most $(1+2w_j)^{M_j}$ bits, of
logarithm at most $3j^2+O(j)$. Enumerating rotations, extensions
and assignments and removing duplicates by sorting costs only
polynomial time in $\log n$ per generated index. One may keep
the canonical rotation representatives at every stage. This proves
the communication and client bounds in Theorem~\ref{thm:quant}.

\subsection{Evaluating a coefficient on a shorter block}

We show that one can evaluate the design back to any height $t$
while preserving the dependence on each individual index. This is
what lets the server tabulate polynomial inputs at height $t$.
Take $E_i=\mathbb F_{2^{C_0 i}}$ with $C_0$ a sufficiently large
absolute integer.

\begin{lemma}\label{lem:onepass}
At a pass at height $i$, binary representatives can be chosen so
that, as formal polynomials over $E_i$,
\begin{equation}\label{eq:slotpass}
       f'_b(X)=\sum_\delta v_\delta f_{a_\delta}(M_\delta(X)).
\end{equation}
Here $b\subseteq a_\delta$. A coordinate of $M_\delta$ at $(k,u)$
uses only entries at $u$, at $u+p$ for $p\in a_\delta$, and at
dummy indices. A dummy uses dummies alone. The list over all $b$
and the rules for its maps can be generated and evaluated in
$2^{O(i^8)}$ time.
\end{lemma}

\begin{proof}
First fix the representative, before separating the choices.
For a tuple in~\eqref{eq:orderedSlots} and a summand
of~\eqref{eq:twoLow} put
\[
 L_{r,q,u}=\sum_{p\in a}(e_p/\zeta_S)^{2^r}
              (X_{q,u+p}+\ind[p\in S]X_{q,u}).
\]
On the Boolean diagonal this is the required Frobenius power.
For each word of~\eqref{eq:row} use $L_{\ell+v,k,u_k}$ in
slot $k$ if $\theta_k=2^v$, and $X_{k,*}$ there if $k$ is blank.
Choose a monomial of $M_B$ with coefficient one. For each digit $r$
assigned to row $k$ in this monomial put $L_{r,D+1+r,u_k}$ in
slot $D+1+r$. No two rows use the same extra slot, by
Lemma~\ref{lem:fine}. Fill unused slots up to $D+8g$ with dummies.
For $h=1$ just use $L_{0,k,u_k}$ and the extra dummies.
Project the product coefficientwise by $\pi_K$, multiply by
the word weight and the original tuple coefficient, and sum.
This defines a binary representative of the required diagonal
values. Kept terms acquire only extra dummies.

Now fix $a,b,S,B$ and the low monomial. Apply~\eqref{eq:interp}
to the projection of the product, using $1+(D+8g)(s-1)$ points.
Write $\widetilde L$ for the forms with the polynomial representatives
of their coefficients evaluated at one such point. Independently fix
a summand $\tau$ in~\eqref{eq:separate}. The substitution for
a nonblank slot $k$ is
\[
       \sum_{v=0}^{m_0-1} w_{\tau,k}(2^v)\widetilde L_{\ell+v,k,u}.
\]
For a blank slot it is
\[
       w_{\tau,k}(0) X_{k,*}
       \prod_{r:\,\text{digit }r\text{ assigned to }k}
                      \widetilde L_{r,D+1+r,u}.
\]
Multiply the first substitution by all unused extra dummies.
Use the product of the interpolation scalar and $v_\tau$ as weight.
For gap one omit the word sum. Expanding $f_a$ gives
exactly~\eqref{eq:slotpass} by distributivity. Every descendant
of a blank slot uses the same old index $u$. The equality now
holds on arbitrary field inputs.

We have $s,g=O(i^2)$ and $\log D=O(i)$. The answer sets cost
$O(i^3)$ bits to specify, as do the choices of at most $h-1$
blank slots. The low monomial list has size $2^{O(h^2)}$.
Both the projection grid and the grids in Lemma~\ref{lem:fine}
fit in $E_i$. That lemma with $P=O(i^2)$ gives the claimed cost,
including the coordinates counted in~\eqref{eq:queryCost}.
\end{proof}

\pa{Descent by one height}
Compose~\eqref{eq:slotpass} back to the lift, then expand the lift.
Write $\phi_1,\phi_2$ for the two interval embeddings at pivot $p$
and $a_1,a_2$ for the child answer sets. All intervening answer sets,
including the output set $b$, are contained in
\[
             A_p=\{p\}\cup\phi_1(a_1)\cup\phi_2(a_2).
\]
Thus a child coordinate at $u$ uses only dummies and indices contained
in $\phi_k(u)\cup A_p$ for child $k$. We have $|A_p|=O(i^2)$.

Following~\cite[Lemma~9.10]{R}, apply a binary linear functional $\psi$ to the coefficient, taking
one fixing 1 at the root. Each lift term has the form $\psi(vUV)$,
where $U,V$ are child coefficients evaluated over $E_i$.
With basis $e_r$ and coordinate maps $\chi_r$ of $E_i$,
\[
            \psi(vUV)=\sum_r\chi_r(U)\psi(ve_rV).
\]
For each child replace its inputs by their polynomial representatives
in one variable over $\F$. The resulting polynomial has binary
coefficients and degree at most $D_{i-1}(C_0 i-1)$, where $D_{i-1}$
is its slot count. This uses the degree in the child's own inputs,
independently of how these were produced. Apply the desired binary
functional to powers of the generator, as in~\eqref{eq:interp}.
Interpolation at $1+D_{i-1}(C_0 i-1)$ points of $E_{i-1}$ followed
by a binary projection fixing 1 expresses the result as an XOR of
binary functionals of the child coefficient over $E_{i-1}$.
The scalar weights are absorbed into the functionals.
The grid fits by~\eqref{eq:slotsCap}. No field embedding is needed.

Consequently a projected coefficient is an XOR of products of two
projected child coefficients with the index restriction above.
A summand, including its pivot, sets, maps and functionals, takes
$O(i^8)$ bits to index, or $O(j^8\log(j+1))$ at the root with
its extra passes. Indeed we specify the choices of the maps, and
evaluate them in succession keeping all coordinates at each step.

\subsection{Preprocessing the terminal inputs}

We adapt the summaries of~\cite[Lemmas~9.12--9.13]{R} to the
ordered slots. Stop at height $t<j$. A label $\eta$ specifies a root answer set
$a$ and one summand at each internal node. This gives $d=2^{j-t}$
terminal blocks. Let $V_\eta$ be the union, in root coordinates, of
all sets $A_p$ along the tree. It contains $a$. By summing over
$2^{j-i}$ nodes at height $i$ we obtain
\[
 |V_\eta|=O(dt^2),\qquad
 \log\#\{(\eta,\sigma):\sigma\in\{0,1\}^{V_\eta}\}
                  = O(dt^8+j^8\log(j+1)).
\]
Indeed $\sum_{i>t}2^{j-i}i^r=O(dt^r)$ for fixed $r$.

On a slice $z|_{V_\eta}=\sigma$, a terminal input at $(k,u)$
depends on the record only through the bits of $u$ in its block.
This follows by composing the index restrictions up to the root,
where the input is $\mathcal T_u(z|_u)$. A dummy is independent of the record.
For every slot and index, record one $E_t$ element per setting of
$u$, and one per dummy. Use zero on inconsistent settings. These
data form a summary of length at most
\[
                  h^{\rm in}_t=C_0tD_t(1+Q_t)
\]
bits. Given any such string $S_l$, the terminal polynomial and its
fixed functional define a bit $H_l(S_l,z)$ by looking up the indicated
inputs on $z$. Here $l$ numbers the blocks. This defines the stored bit even for arbitrary
strings that no query produces.

For each pair $(\eta,\sigma)$ store, at all tuples of summaries,
the bit
\begin{equation}\label{eq:shortStore}
 \sum_{z:\,z|_{V_\eta}=\sigma} x_z\prod_{l=1}^d H_l(S_l,z).
\end{equation}
Both servers can use the same linear encoding. Online, for every
pair, form the actual summaries from the query, read one bit and
route it to $(a,\sigma|_a)$. To compute one entry, extend its
setting and the slice arbitrarily to a record and apply the maps
down its path. The index restriction proves independence of the
extension. For each label and record exactly one slice contributes.
The descent identity therefore gives~\eqref{eq:twoAnswer} after
XOR at each destination. The destinations are fixed and no address
depends on a stored bit.

\pa{Cost}
Use fixed-length codes at each node, assigning zero to invalid
choices. The number of bits in a probe address, including the
summaries, is at most
\[
           O(dt^8+j^8\log(j+1))+d h^{\rm in}_t .
\]
For each pair the maps and all summary entries can be computed
in $O_t(1)2^{O(j^8\log(j+1))}$ time. This covers traversing the
tree separately for each entry and computing all intermediate
coordinates. Fields of degree $O(j^2)$ can be constructed by
trial division, with binary order used for all bases and grids.
At fixed $t$ even a full expansion of the terminal polynomials
has cost depending only on $t$. Thus online time, including
enumeration, addresses, probes and XOR gates, is at most
\[
             O_t(1)2^{O(dt^8+j^8\log(j+1))}.
\]
Take $L=\log(2/\eps)$ and $t=t_0+\ceil{L+8\log(L+1)}$.
Since $2^j=O(\log n)$, an absolute $t_0$ makes the first term in
the exponent at most $(\eps/2)\log n$. The second is $o(\log n)$.
For $j\le t$ evaluate the same answers directly, absorbing the
finite cost in the constant depending on $\eps$.

Finally $dh^{\rm in}_t=O(t(1+Q_t)\log n)$ by~\eqref{eq:slotsCap}.
Scanning the padded database for each stored bit costs only a
further polynomial factor of absolute degree for fixed $t$.
Thus storage and preprocessing admit an exponent
$C(\eps)=O(1+t(1+Q_t))$. By~\eqref{eq:queryCost} and
$t=L+O(\log(L+1))$,
\[
        \log C(\eps)\le c_* L^2+O(L\log(L+1)).
\]
This proves Theorem~\ref{thm:quant}. \hfill$\square$

\section{Conclusion and Open Questions}

With polynomial storage, the quadratic communication exponent for
ordinary two-server PIR is achievable with $O(n^\eps)$ online
work for every fixed number of servers, even if all but one collude.
For two servers we can also bound the storage exponent explicitly
without changing the client protocol as $\eps$ varies.

Can one bound storage by $n^c$ with $c$ independent of $\eps$,
even for two servers~\cite[Section~12]{R}? In~\eqref{eq:shortStore}
the number of bits per terminal summary still grows too quickly
with the stopping height.

Can one retain the same online guarantee with polylogarithmic
communication even for two servers? Wang~\cite{WL} proved that in
Ragavan's Boolean designs the total size of the explicit query and
answer tables grows faster than any polynomial in the address length.
The question remains open for general PIR protocols.

\appendix
\section{Separating the choices in a flag argument}\label{sec:counts}

We first isolate the compression step from the PIR protocol.
Let $V$ be a binary vector space of dimension $m$. For a point $t$
and an ordered tuple $\sigma$ of $D$ binary linear forms on $V$,
$\ev(t;\sigma)$ evaluates a function $g(t;\sigma)$ that is linear
in each form separately and has Boolean degree at most $k$ in $t$.
A form detects $t$ if its value there is one. We allow values of $g$
in any binary vector space. All lists below count multiplicities
modulo two.

\begin{lemma}[Histories with count constraints]\label{lem:history}
Let $h,D\ge1$, $k=h-1$, $m=24h+3\ceil{\log D}$ and
$L=h+\ceil{\log(D+1)}$. Fix $e\in V$ and $\varphi\in V^*$ with
$\varphi(e)=1$. There is a list $\Ltr$ for which
\begin{equation}\label{eq:ev}
 \ev(e;\varphi,\ldots,\varphi)=
               \sum_{(t;\sigma)\in\Ltr}\ev(t;\sigma)
\end{equation}
on the functions above. In every summand at most $k$ forms detect $t$.

The list can be represented by at most $2^{O(L^3)}$ descriptions.
Each description fixes a point $t$, an integer vector $c$ of length
$O(L^2)$ with entries in $[0,D]$, and for every slot $i$ a list
$\mathcal H_i$ of at most $2^{O(L^2)}$ pairs $(\sigma_i,b_i)$
with $b_i$ a zero-one vector of the same length as $c$.
It contributes the tuples obtained by picking one pair per slot with
$\sum_i b_i=c$ over the integers. All descriptions and local lists
can be generated deterministically in $2^{O(L^3)}$ time.
\end{lemma}

The evaluation identity without the size and representation
conditions is Ragavan's Corollary~6.21. We give the argument because
the choices made in splitting a difference determine whether we can
sum its descendants quickly.

\subsection{A symmetric rule on a prefix}

Fix $d\ge1$ and $u\ge1$, and set $r=u+d-1$.
For a multilinear polynomial $f(z)=\sum_S f_S z^S$ on $r$ bits there
are binary constants $a_\ell,b_\ell$, depending only on $r,d$, such that
\begin{equation}\label{eq:layers}
  f(0)=\sum_{\ell=u}^r a_\ell\sum_{|z|=\ell} f(z)
             +\sum_{\ell=d}^r b_\ell\sum_{|S|=\ell} f_S .
\end{equation}
Here $|z|$ denotes Hamming weight. To prove this, truncate $f$ to
degrees below $d$, obtaining $p$. Expand $p(1+x)$ in the
bits of $x$, then evaluate at $x=1$. The coefficient indexed
by $A$, $|A|<d$, is $\sum_{B\subseteq A} p(1+\ind_B)$.
Thus the weight of each point $z$ depends only on its number
$r-\ell$ of zero coordinates, and vanishes when $r-\ell\ge d$.
With out-of-range binomial coefficients set to zero,
\[
 a_\ell=\sum_{q=0}^{d-1-(r-\ell)}\binom{\ell}{q}\pmod 2,\qquad
 b_\ell=\sum_{v=u}^{r} a_v\binom{r-\ell}{v-\ell}\pmod 2.
\]
The second expression counts the omitted monomials on replacing
$p$ by $f$. This proves~\eqref{eq:layers}.

The prefix matters. In a split we may have more than $r$ available
slots. We vary just the first $r$ of them and fix the other coordinates
of $z$ at zero. Equation~\eqref{eq:layers} then depends only on the
cutoff index and a weight. An arbitrary selection of points on
the layers need not have this property.

\subsection{A split and its profile}

Fix a flag $0=E_0\subset E_1\subset\cdots\subset E_m=V^*$ with
$\dim E_p=p$ and $\varphi\in E_1$. In a quotient we use the current
dimension and flag. Write $\delta(x,y;\sigma)=\ev(x;\sigma)+\ev(y;\sigma)$,
$w=x+y$, $I=\{i:\sigma_i(w)=1\}$ and $U=|I|$. For $U\ge2$ put
\[
 T=U-1,\quad d=\ceil{T/4},\quad a=\floor{T/8},\quad
 U'=U-d,\quad u=d+a,\quad r=u+d-1 .
\]
Then $r+a\le U'$ since $3\ceil{T/4}+2\floor{T/8}\le T+2$
(check residues modulo eight). In particular $r\le U$.

Suppose at most $a$ forms lie outside $E_p$, where $p$ is below
the current dimension. Pick $v\in E_p^\perp\setminus E_{p+1}^\perp$.
Some form in $E_p$ detects $w$, since $a<U$. Therefore we can
choose $\mu\in E_{p+1}$ with $\mu(v)=1$ and $\mu(w)=0$ by adding a
form in $E_p$ if necessary. We choose both $v$ and $\mu$ canonically
from the flag, $w$ and $p$ alone, using fixed binary coordinates.

Let $I_0$ be the first $r$ slots of $I$ in the original order. For
$z$ supported on $I_0$ write $\sigma^z_i=\sigma_i+z_i\mu$.
For $S\subseteq I_0$ let $\sigma[S]$ replace $\sigma_i$ by $\mu$ on $S$.
In $f(z)=\delta(x,y;\sigma^z)(g)$ the coefficient $f_S$ is
$\delta(x,y;\sigma[S])(g)$ by multilinearity in the forms.
Apply~\eqref{eq:layers}. This gives three kinds of children.
\begin{align*}
 &\delta(x,y;\sigma[S]) && (|S|\ge d,\ b_{|S|}=1),\\
 &\delta(x,x+v;\sigma^z),\quad\delta(x+v,y;\sigma^z)
                          && (|z|\ge u,\ a_{|z|}=1).
\end{align*}
The two children on the second line sum to $\delta(x,y;\sigma^z)$.
Their counts are at most $|z|+a$ and $U-|z|+a$, since at most $a$
forms detect $v$. Both are at most $U'$. The first line has count
$U-|S|\le U'$. Repetition reaches count at most one in $O(\log(D+1))$
splits because $U'-1\le3(U-1)/4$.

\pa{Availability of the flag levels}
At the start of the round after $q$ quotients let $P=128^qD$ and
$B=4/3$. We maintain for all $l$ that the number outside $E_l$ is
at most $P B^{-l}$. This holds initially. Within the round use
\[
                 p=\ceil{\log_B(8P/T)}
\]
at each split, computing the ceiling by integer comparisons.
Since the next $T$ is at most $T/B$, these levels strictly increase
on a branch. Thus earlier
changes, all in $E_p$, cannot increase the count outside the current
$E_p$. That count is at most $P B^{-p}\le T/8$.
Also $p+1\le m-q$ by $\log_B2<3$, $q\le h-1$ and our choice of $m$.

For any fixed $l$, the count outside $E_l$ can increase only at steps
with $p\ge l$. At the first such step $T<8BP B^{-l}$. The successive
values of $T$ decrease geometrically by a factor at most $3/4$, and
at most $U\le2T$ slots change per step. Thus at the end the count
is at most $(1+64B)P B^{-l}<128P B^{-l}$. This argument also covers
a branch that never reaches level $l$.

\subsection{Quotients and the information kept on a branch}

When the remaining degree is zero, replace $\ev(x;\sigma)$ by
$\ev(0;\sigma)$. Otherwise expand it as $\ev(0;\sigma)+
\delta(x,0;\sigma)$ and split the difference as above. Ignore a
difference with zero direction. At a nonzero terminal direction $w$,
freeze the unique slot detecting $w$ if there is one. All active
forms left belong to $w^\perp$, the dual of $V/\langle w\rangle$.
For these forms consider the function on the quotient given by
\[
     \bar g(\bar z;\tau)=g(z;\tau,\sigma_{\rm frozen})+
                          g(z+w;\tau,\sigma_{\rm frozen}).
\]
The notation re-inserts the frozen form in its original slot if one
exists. The displayed sum is independent of the representative.
In coordinates with $w$ last, the difference takes the coefficient
of the last bit, so the degree decreases by one. The function remains
linear in every active form. Apply the procedure recursively at the
image of the first endpoint of the terminal difference. On returning,
each evaluation gives two evaluations, at a fixed linear section of
its point and at that lift plus $w$. Active forms have the same
values on both lifts. Each quotient restores at most one extra
detecting slot, giving the detection bound in~\eqref{eq:ev}.

For the quotient flag, take the chain $E_l\cap w^\perp$ and suppress
its repeated space. Its $l$-dimensional member contains $E_l\cap w^\perp$.
Consequently the preceding profile estimate proves the invariant
for $q+1$. Fix all quotient bases and sections by binary elimination.

\pa{Recording the global choices}
To finish Lemma~\ref{lem:history}, follow one summand through this
expansion. We record the following data, guessing the integers and
enforcing them locally as described below.
\begin{enumerate}
\item In each round record whether the summand stops at zero or
uses the difference. For each split record $U$, the original index
$z_0$ of the last slot of $I_0$, the child type, and the weight
$\ell$ on that line. Reject weights outside the prescribed layers
or with zero coefficient.
\item At a terminal difference record the index of the frozen slot or
the absence of such a slot, and the bit choosing the lift when
returning. Enforce the terminal condition on every active slot.
Discard zero directions. At degree zero the stop is compulsory.
\end{enumerate}
The data determine all points, directions, flags and auxiliary forms
by the canonical rules above. In particular they determine the final
point $t$ without knowing the local histories. The number of splits
is $O(h\log(D+1))$. The data use $O(L^3)$ bits.

For a fixed record each slot starts with $\varphi$. At a split it can
test whether it belongs to $I$ using its current form. It belongs to
$I_0$ precisely when it is also at most $z_0$. Require $z_0\in I$.
Reject any record that uses a frozen slot as a later cutoff or
freezes it again. Locally branch on selection or omission for members of
$I_0$ only, and make the indicated change of form. Record three
indicator bits for membership in $I$, membership in $I_0$ and selection.
Their totals must be $U,r,\ell$, respectively. A frozen slot
contributes zeros in subsequent rounds. At the end of a round the
local detection bit must equal the prescribed one for that slot.
Unfrozen forms descend to the quotient. After the recursion each
slot can recover its own final form by pullback, restoring a frozen
form when its round is reached.

These are exactly the count constraints in the lemma. The requirement
on slot $z_0$ makes the cutoff unique, even across stretches of
ineligible indices. Every branch of the original expansion gives one
such record and one choice of local histories. Conversely, at each split
the record fixes the direction and the auxiliary forms. The counts fix
the prefix length and the number selected. The local histories specify
which slots were selected, so they recover the branch with its multiplicity.
Invalid global guesses can be dropped when the canonical operations
are undefined. A slot has at most two choices per split. Enumerating
the records and their individual slot lists therefore takes
$2^{O(L^3)}$ time, proving Lemma~\ref{lem:history}. \hfill$\square$

\section{A separated representation of the row polynomial}\label{sec:row}

We use two elementary forms of interpolation. For a field
$A=\mathbb F_{2^v}=\F[\theta]$ in a polynomial basis, let
$[c](X)$ denote the polynomial of degree below $v$ representing $c$.
If $\pi:A\to\F$ is linear and a product has $M$ factors $c_i$, then
\begin{equation}\label{eq:interp}
      \pi\left(\prod_i c_i\right)
         = \sum_{x\in\Xi} \omega_x \prod_i [c_i](x)
\end{equation}
over any characteristic-two field $E$ with
$|\Xi|=1+M(v-1)$ distinct points. Indeed apply
$\sum_d p_d X^d\mapsto\sum_d p_d\pi(\theta^d)$ to the Lagrange
basis for degree at most $M(v-1)$. This holds coefficientwise for
formal products with binary indeterminates. The same proof interpolates
a polynomial over $\F$ of total degree $M$ after replacing its inputs
by polynomial representatives. We will also extract integer counts
by interpolating a polynomial in one variable per count, of degree
at most $D$ in each. This uses $(D+1)^c$ grid points for $c$ counts.
No exponent is reduced modulo the characteristic.

\subsection{The high powers}

Identify $V$ of Lemma~\ref{lem:history} with $A=\mathbb F_{2^m}$,
take $e=1$ and fix $\varphi(1)=1$. Write $\sigma(z)=\Tr(\widehat
\sigma z)$ by trace duality. Use the alphabet
$\mathcal C=\{0,1,2,4,\ldots,2^{m-1}\}$ with blank $0$. Following
Ragavan~\cite[Section~6.3]{R}, define
\[
 q_{t,\sigma}(0)=\sigma(t),\qquad
 q_{t,\sigma}(2^l)=(\widehat\sigma(1+t))^{2^l}.
\]
For a binary linear projection $\pi_A$ fixing 1 put
\begin{equation}\label{eq:weights}
 W(\theta)=\pi_A\left(
     \sum_{(t;\sigma)\in\Ltr}\prod_{i=1}^D q_{t,\sigma_i}(\theta_i)
                    \right) \quad(\theta\in\mathcal C^D).
\end{equation}
Three properties will be useful. First, a word with $h$ or more
blanks has weight zero. Second, the sum of the weights is one.
Third, fixing nonblank letters $c_i$ on a nonempty subset $S$ gives
total weight zero whenever $\wt(\sum_{i\in S}c_i)<h$.
Indeed the sum over all letters of a slot is $\sigma(1)$.
Before projection the expression to sum over the list for the
third property is
\[
 (1+t)^{\sum_{i\in S}c_i}\prod_{i\in S}\widehat\sigma_i^{c_i}
                           \prod_{i\notin S}\sigma_i(1).
\]
It is linear in each form and has degree at most
$\wt(\sum_{i\in S}c_i)$ in $t$ by Frobenius. Equation~\eqref{eq:ev}
evaluates it at $(1;\varphi,\ldots,\varphi)$, giving zero. The empty
subset gives one. The blank bound follows from detection.

\begin{proposition}[Separation]\label{prop:sep}
Over any binary extension $E$ of size at least $1+Dm$,
there are scalar weights $v_\gamma$ and single-slot arrays
$w_{\gamma,i}:\mathcal C\to E$ with
\begin{equation}\label{eq:separate}
             W(\theta)=\sum_{\gamma} v_\gamma
                             \prod_{i=1}^D w_{\gamma,i}(\theta_i).
\end{equation}
There are $2^{O(L^3)}$ summands, computable in $2^{O(L^3)}$ field
operations and binary steps for fields of degree $O(L)$.
\end{proposition}
\begin{proof}
For a description in Lemma~\ref{lem:history} use formal variables
$\vec{z}$ indexed by its counts. For a fixed word its contribution
before projection is
\[
 [\vec{z}^c]\prod_{i=1}^D\left(
      \sum_{(\sigma_i,b_i)\in\mathcal H_i}
             q_{t,\sigma_i}(\theta_i)\,\vec{z}^{b_i}\right).
\]
Replace each letter weight by its polynomial representative in $X$.
The degree in $X$ is at most $D(m-1)$ and that in each $z_l$ is at
most $D$. Apply~\eqref{eq:interp} for $\pi_A$ and the count grid for
$[\vec{z}^c]$. At each grid point every parenthesized sum depends
on a single letter. There are at most
$(1+Dm)(D+1)^{O(L^2)}=2^{O(L^3)}$ grid points per description.
The local lists give all entries at the claimed cost. All operations
are on polynomials before evaluation in $E$, so no embedding of $A$
in $E$ is required.
\end{proof}

\subsection{Filling the blanks}

Set $l=8h$. For each nonempty set $B$ of at most $h-1$ blanks use
a binary $l$ by $|B|$ matrix $C$ whose nonzero messages give codewords
of weight at least $2h-1$. A uniform matrix works with positive
probability since
$2^{h-1}\sum_{i\le 2h-2}\binom{8h}i 2^{-8h}<1$
by the binary entropy bound $H_2(1/4)<7/8$. Choose the first working
matrix in binary order.

Here is the small-code argument of~\cite[Lemmas~6.1--6.2]{R}.
Let $p$ be the multilinear Boolean polynomial equal to $\prod_{i\in B}g_i$
within distance $h-1$ of each $Cg$, and zero elsewhere. These balls
are disjoint. Put
\[
 M_B(Z)=p\left(\left(\sum_{i\in B}C_{r,i}Z_i^{2^r}
                              \right)_{0\le r<l}\right),\qquad M_\emptyset=1.
\]
At a Boolean center $g$, translating $p$ by $Cg$ leaves no terms
of degrees one through $h-1$, by Boolean inversion on those supports.
Each nonconstant translated term uses distinct digit
positions $r$. Its total degree $v$ satisfies $v<2^l$ and
$\wt(v)\ge h$. Thus $M_B$ has gap $h$. In each monomial of $M_B$
at most one row uses any digit $r$. The search, inversion and listing
of all its monomials cost $2^{O(h^2)}$ time per $B$.

For a word $\theta$ write $B(\theta)=\{i:\theta_i=0\}$. Define
\begin{equation}\label{eq:row}
 R(Z)=\sum_{\theta:\,|B(\theta)|<h} W(\theta)\,
               M_{B(\theta)}(Z)\prod_{i\notin B(\theta)}
                                      Z_i^{2^l\theta_i}.
\end{equation}
Its degree is at most $(2^l-1)+(D-|B|)2^{l+m-1}$ on a term with
blanks and at most $D2^{l+m-1}$ otherwise. Thus $\deg R<
2^{32h+4\ceil{\log D}}$, and the sum of the digit weights in a term
is at most $D+l$.

To verify~\eqref{eq:gap}, translate by $g$. A nonconstant term
from a translated $M_B$ already has $h$ ones below digit $l$, and
all other factors contribute multiples of $2^l$. For the constant
part of $M_B$, expand the high powers by Frobenius. Taking nonconstant
factors on $S$ with letters $c_i$ leaves $\prod_{i\notin S}g_i$
times the sum of weights of precisely the words fixed on $S$.
The three properties of~\eqref{eq:weights} give the gap and the
constant term. This proves the row bounds used in Lemma~\ref{lem:atom}.
\section{Verification}\label{sec:verification}

\begingroup\small
\pa{Formal scope}
The Lean files use \texttt{Std}. The theorem \texttt{Ordered.orderedGap}
proves the coefficient recurrence of Lemma~\ref{lem:ordered}
using accuracy, the support conditions for right padding and a zero
block at index zero.
\texttt{Majority.accuracy} checks one old bit for arbitrary pads.
\texttt{Short.shortGap} applies the recurrence to these blocks.
For $s\ge d+2h-2$, \texttt{Intervals.coefficients} identifies the
coefficients of the masked majority sum with this recurrence,
checking the fit at each cut. \texttt{Pass.separate} proves the
pass identity for any response of the prescribed accuracy, and
\texttt{Intervals.maskedSplit} specializes it to that sum.

\texttt{Coalition.identicalLaw} proves equality of view distributions
under a fixed sequence of mask steps with one fresh fair bit per step.
It assumes equal initial laws on finite uniform samples, visible updates
determined by the view and visible messages, and locally computable
shifts when both endpoints are visible. \texttt{PadTape.tapePermutation}
and \texttt{Coalition.sameView} give the tape bijections.
For servers holding bit strings, \texttt{Review.Views.coupling}
constructs such a bijection for any fixed sequence of local
appends and pairwise masks given matching initial views.

\texttt{Slots.exactContraction} checks~\eqref{eq:bottom} on finite trees
with distributive weights. The theorem \texttt{Lookup.retrieve} proves XOR
retrieval for point coefficients. \texttt{Decode.decode} assumes inner
correctness, correct XOR shares and equality of each expanded term
with its weighted lookups on every record. \texttt{Decode.onePass}
derives this equality and proves retrieval for one fitting majority
pass in the algebraic expansion. It does not model server ownership
or the layout of the lookup tables.

\texttt{Budget.total} sums charges under local bounds on budget growth
and cost by height.
In Appendix~\ref{sec:counts}, \texttt{Review.Layer.layers} proves~\eqref{eq:layers} for arbitrary
binary coefficients by Boolean inversion and Pascal recursion.
\texttt{Review.Arith.split} checks the split inequalities.
\texttt{Cutoff.existsCut} and \texttt{Cutoff.unique} give the unique
active detecting slot at each feasible positive rank.
The digit identities \texttt{Review.Digits.complement} and
\texttt{Review.Digits.low\_high} check the weight calculations
for homogenization and the row gap.

For Section~\ref{sec:quant}, \texttt{Design.involutive} checks that
flipping a specified cell in each query table is an involution.
Given a duplicate-free record list containing the target and
identity~\eqref{eq:twoDesign} on the record-induced shifts,
\texttt{Design.decode} proves retrieval by summing the selected
answer coordinates. It uses the parity lemmas in \texttt{Lookup}.
The theorems \texttt{Design.liftBudget} and \texttt{Design.passBudget}
check the two updates in~\eqref{eq:slotsCap}, assuming $g\le T$
for a pass.

The row construction, the verification of the privacy hypotheses
for the protocol, the implementation of all passes by local lookups
and the full complexity bounds are proved in the text.
\par\endgroup

\newpage
\pa{Finite checks}
The program \texttt{verify.py} checks the low-omission coefficients
of the ordered words as Boolean polynomials after~\eqref{eq:mask}.
It tests all $16{,}384$ inputs for $d=h=2$, unequal interval lengths
with position-dependent coefficients, and overlapping supports.
The program \texttt{protocol\_check.py} checks three one-bit blocks,
all eight targets and eight unit databases with one tape per target,
using ordered majority at gap two and a gap-one row over $\mathbb F_8$.
It also enumerates the $32$ seeds of a separate three-pad example
for each of two targets to check every two-server marginal, and
tests~\eqref{eq:bottom} with repeated names.

The program \texttt{row\_check.py} tests symmetric layers through
$512$ slots and compares flag expansions with local descriptions.
Put $P(X)=X^3+X^5+X^6$ and
$R(X,Y)=X^8Y^{16}+P(X)Y^{16}+X^8P(Y)$.
Since $P(X+a)=P(X)+a$ for a bit $a$, translation by $(a,b)$
gives $ab+R(X,Y)+bP(X)+aP(Y)$, with gap two.
The degree is $24$. The program checks the top two degrees of the
five-position homogenization over $\mathbb F_{32}$ for every
choice of ten pads and two old bits, using $131{,}072$ evaluations.

For Section~\ref{sec:quant}, \texttt{design\_check.py} tests ordered
substitutions and retrieval on seven-bit addresses for all targets
and unit databases with one query tape. The program
\texttt{fine\_check.py} tests direction choice, shell multiplicities
and splitting, and checks the schedule through height 100 by integer
comparisons. The finer row representation, descent and asymptotic
estimates are proved in the text.

\end{document}